\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[textwidth=6in,textheight=8.45in,centering]{geometry}
\usepackage{xcolor}
\definecolor{sea}{RGB}{12,74,92}
\usepackage[colorlinks=true,allcolors=sea,bookmarksnumbered=true,pdfauthor={David Ganz},pdftitle={Algebraically independent projective ranks and fractional Haemers bounds}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\color{sea}\bfseries Algebraically independent projective ranks and fractional Haemers bounds}
\author{David Ganz\\[-1pt]\small\href{https://orcid.org/0009-0007-5800-6981}{ORCID 0009-0007-5800-6981}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct finite graphs whose projective ranks are algebraically independent over the rationals. The same values occur as fractional Haemers bounds of the complements over every field of characteristic different from two, and as the infima of these bounds over all fields. We also obtain algebraically independent projective packing numbers. The construction encodes the ranks of powers of partial shifts by partitions and orthogonality constraints. A rank estimate with a summable error forces a value of a Mahler function. Rounding the numbers of chains above each length gives representations at every common rank $r$ with additive error $O(\log(2r))$ in ambient dimension. No finite rank attains the limiting ratio.
\end{abstract}
\tableofcontents

\section{The values of fractional graph parameters}

In a projective representation of a graph, adjacent vertices receive orthogonal subspaces of the same positive dimension $r$. Dividing the ambient dimension by $r$ and taking an infimum gives projective rank. Each candidate is rational. Palmowski \cite[Ch.~4]{Palm} asked whether the infimum can be irrational and whether a finite representation must attain it. A related question arises when subspaces are replaced by the two factors of a block matrix. We give one construction that handles both optimization problems.

For an integer $c\ge3$ put
\[
 g_c(z)=\sum_{i\ge0} c^{-i}z^{2^i},\qquad
 \theta_c=\frac{1}{1+2g_c(1/2)} .
\]
We denote projective rank by $\xi_f$, projective packing number by $\alpha_p$ and the fractional Haemers bound over a field $k$ by $\mathcal H_f(\,\cdot\,;k)$. A bar denotes graph complementation.

\begin{theorem}\label{main}
There are effectively constructible finite simple graphs $G_c,H_c$ and integers $N_c,J_c$ with
\begin{align*}
 \xi_f(G_c)&=\mathcal H_f(\overline{G_c};k)
 =\inf_{K}\mathcal H_f(\overline{G_c};K)=N_c-\theta_c,\\
 \alpha_p(H_c)&=J_c+\theta_c
\end{align*}
whenever $\operatorname{char} k\ne 2$. The infimum ranges over all fields. In characteristic two the bound for $\overline{G_c}$ is at least $N_c$. Both orthogonal parameters have the same values over the reals and the complex numbers.

Each of the two families $(N_c-\theta_c)_{c\ge3}$ and $(J_c+\theta_c)_{c\ge3}$ is algebraically independent over $\mathbb Q$. None of these values is attained in finite dimension.
\end{theorem}

\begin{theorem}\label{rate}
For each $r\ge1$ there is a real projective representation of $G_c$ of common rank $r$ in dimension at most
\[
 r(N_c-\theta_c)+O_c(\log(2r)).
\]
Over every field of characteristic different from two there is a fitting matrix for $\overline{G_c}$ with $r$-by-$r$ identity diagonal blocks and rank at most this bound, uniformly in the field. In dimension $r$, real projective packings of $H_c$ achieve total rank at least $r(J_c+\theta_c)-O_c(\log(2r))$.
\end{theorem}

In particular each parameter in Theorem~\ref{main} generates a field of infinite transcendence degree as the input graph varies, with the field of coefficients fixed as indicated for $\mathcal H_f$. The two displayed families are related by affine equations at the same $c$.

\subsection{Background}
Man\v{c}inska and Roberson \cite{MR} introduced projective rank in the study of quantum graph homomorphisms. Roberson \cite{Rob} studied projective packings. For other descriptions of projective rank see Hogben, Palmowski, Roberson and Severini \cite{HPRS} on fractional minimum positive semidefinite rank and Paulsen et al.\ \cite{Paul} on tracial formulations.
The matrix parameter comes from the study of Shannon capacity \cite{Shannon,Lovasz,Haemers}. The fractional version appeared in Blasiak's dissertation \cite{Blasiak} and was studied by Bukh and Cox \cite{BC}, who proved multiplicativity and characteristic separations. Both the fractional Haemers bound and projective rank after complementation occur in the asymptotic spectrum of graphs \cite{Zuiddam}. Our result concerns these bounds. We do not compute the Shannon capacities of the examples.

\subsection{How a finite graph specifies an infinite sum}
We first convert a packing optimum to an equal-rank infimum. We then check the arithmetic of the proposed values independently of the graph. The main construction arranges that the ranks of powers of two maps satisfy approximate recurrences. One recurrence forces geometric decay. The other samples it at $0,1,3,7,\ldots$. A fixed penalty pays for the error in \emph{all} these samples, since the weight at step $i$ is $c^{-i}$ while the error grows as $2^i$.

There are two further issues. First, finite shifts must realize all the recurrences at once. Counting chains by their tails lets us do this at every scale. Second, a graph can impose zero products but cannot directly impose sums of words. We encode the sums using an auxiliary binary register, eliminate conjugation relations by the construction of Slofstra \cite[\S4]{Slo}, and convert the remaining partition sums into a rank objective. We keep track of rank losses in both directions.

\section{From packing to equal ranks}\label{layer}

In the orthogonal model assign orthogonal projections on a common real or complex space of dimension $m>0$ to the vertices of a graph $H$, with zero products on edges. In the algebraic model over a field assign arbitrary idempotents with both products zero on edges. In either model let $s(H)$ be the supremum of the sum of their ranks divided by $m$, permitting zero ranks. Write $u(H)$ for the infimum of ambient dimension divided by common rank when all ranks are equal and positive.

In the complex orthogonal model these are the projective packing number and projective rank. In the algebraic model $u(H)=\mathcal H_f(\overline H;k)$. Recall that a fitting matrix for a graph has identity blocks of size $r$ on the diagonal and zero blocks for distinct nonadjacent vertices. Its other blocks are unrestricted. One takes the infimum of rank divided by $r$ over all such matrices and all positive $r$ \cite{BC}. To check the equality, write each rank-$r$ idempotent as $U_iV_i$ with $V_iU_i=I_r$. The edge conditions are $V_iU_j=0$ in both orders. Stacking the rows and columns gives a block matrix fitting $\overline H$ of rank at most the ambient dimension. Conversely factor any fitting block matrix of rank $m$ with identity diagonal blocks through dimension $m$ to recover the idempotents.

\begin{lemma}[Layers]\label{layers} Let $H$ have $n\ge1$ vertices. For any $L\ge n$ form a graph $G$ with a clique of $L$ anchors and vertices $(i,l)$ indexed by vertices of $H$ and layers $1\le l\le L$. Each $(i,l)$ is adjacent to all anchors except $l$. Each layer induces $H$. Between different layers join exactly the vertices with different first indices. In each model separately,
\[
 u(G)=L+n-s(H).
\]

\end{lemma}
\begin{proof}
For the upper bound take a packing in dimension $m$ with individual ranks $r_i$. Use $L$ copies of the ambient space as anchors and a separate private summand of dimension $m-r_i$ for each $i$. At $(i,l)$ use the original idempotent in layer $l$ together with identity on the private summand for $i$. This has rank $m$ and obeys every conflict.

Conversely take an assignment of common rank $m$ in dimension $Lm+f$. Decompose by the anchors and the complementary idempotent $I$ minus their sum. Each $(i,l)$ uses only anchor $l$ and the remaining $f$-space. In the orthogonal model project each assigned space onto the remaining space. In any selection with all indices $i$ distinct and all layers distinct these projected spaces are orthogonal, since the anchor components were orthogonal already. Partition the $nL$ positions into $L$ such selections by $l-i$ modulo $L$. Thus the sum of projected dimensions is at most $Lf$. Intersecting the assigned spaces with their respective anchors costs just these dimensions. Some layer retains total dimension at least $nm-f$ inside its anchor, giving the bound.

In the algebraic model the projection argument need not preserve the pairing. Instead, factor each assigned idempotent as above. Let $M$ be the block matrix of all products $V_{i,l}^{F} U_{j,k}^{F}$ of the components through the remaining space $F$. Its rank is at most $f$ and its blocks vanish if both indices differ. The following elimination keeps decoder rows unchanged at first.

Whenever the row space has a nonzero subspace $T$ supported on column blocks with a single first index $i$, restrict the input at each $(i,k)$ to the annihilator of the corresponding restriction of $T$. Use bases of these smaller input spaces to update the matrix. The total input dimension lost is at most $L\dim T$, and the matrix rank drops by at least $\dim T$ because all rows in $T$ disappear. Continue until no such subspace exists. Write $r$ for the final rank. The total cost so far is at most $L(f-r)$.

For each fixed $i$ deleting the columns with index $i$ is now injective on the row space. Under this deletion the row groups $(i,l)$ for different $l$ have disjoint supports, by the zero pattern. Thus the sum of the row group ranks for this $i$ is at most $r$. In each decoder retain the linear combinations of its rows annihilating the entire remaining matrix of products in that row group. The total decoder dimension lost is at most $nr$. All remaining products through $F$ vanish.

On a retained input subspace of dimension $m-a$ and a retained decoder subspace of dimension $m-b$ at the same position, the pairing through the anchor now equals the ordinary evaluation pairing by $V_{i,l}U_{i,l}=I_m$. It has rank at least $m-a-b$. Select dual bases on a nondegenerate subpair of its rank. Across any edge inside the layer the anchor products are zero because the full and remaining-space products both vanish. Thus each layer supplies a packing inside its anchor. The total loss is at most $L(f-r)+nr\le Lf$. Again some layer retains at least $nm-f$, as desired.
\end{proof}

\section{Independence of the numbers}\label{arithmetic}

\begin{proposition}
The family $(\theta_c)_{c\ge3}$ is algebraically independent over $\mathbb Q$.
\end{proposition}
\begin{proof}

Fix distinct integers $c_1,\ldots,c_s\ge3$. The functions $g_{c_j}$ are algebraically independent over $\mathbb C(z)$. Suppose otherwise and clear denominators, writing a nonzero relation
\[
 \sum_{t=0}^{b} z^t P_t(g_{c_1},\ldots,g_{c_s})=0 .
\]
Let $r\ge1$ be the largest total degree in the variables of any $P_t$ and take $t_0$ for which its homogeneous degree-$r$ part is nonzero. Extract the coefficient of
\[
 z^{t_0+2^{i_1}+\cdots+2^{i_r}},\qquad
 i_1<\cdots<i_r,\quad 2^{i_1-1}>b .
\]
For $t<t_0$ the remaining exponent has more than $r$ ones in binary. For $t>t_0$ a borrow from $2^{i_1}$ leaves at least two ones below that position, again giving more than $r$ ones. Only $t=t_0$ contributes and one must use the $r$ distinct powers, each once. Indeed binary carrying strictly decreases the count of terms.

Let $B$ be the symmetric multilinear form polarizing that homogeneous part and $v_i=(c_1^{-i},\ldots,c_s^{-i})$. The coefficient is $r!\,B(v_{i_1},\ldots,v_{i_r})$. Choose $r$ separated successive blocks of $s$ sufficiently large consecutive indices and vary each $i_j$ in block $j$. In every block the vectors span by the Vandermonde determinant. Thus $B=0$, a contradiction.

Now apply Nishioka's theorem \cite{Nis} in the form of \cite[Thm.~1]{AF}. The convergent series and the constant function one satisfy an invertible linear Mahler system by
\[
 g_c(z)=z+c^{-1}g_c(z^2).
\]
The triangular system has constant nonzero determinant and polynomial entries over $\mathbb Q$, so $1/2$ is a regular algebraic point inside the unit disk. The transcendence degree of the values is therefore $s$. The individual changes from $g_c(1/2)$ to $\theta_c$, and then to either asserted graph value, are invertible rational transformations over $\mathbb Q$. This proves the proposition and gives the independence assertions once the graph formulas hold.
\end{proof}

\section{Rank estimates for a finite system}\label{system}
\subsection{Equations in involutions}

Fix $c\ge3$. A sign $x$ satisfies $x^2=I$. An event is $(I+x)/2$. Star denotes formal reversal of products fixing each sign and scalar. Require every equation below together with its reversal. A partial map $U$ from event $P$ onto event $Q$ is written $xyP$ with fresh signs and satisfies
\[
 U=QUP,\qquad U^* U=P,\qquad UU^*=Q.
\]
We also allow sums of disjoint events for the endpoints. Containment means absorption in both orders. A partition requires pairwise zero products in both orders and the prescribed sum.

Partition the identity into $F,E_1,\ldots,E_c$. On $F$ take a partial map $T$ with both endpoints contained in $F$, final event $Q$. On each $E_j$ take such a map $S_j$ with final event $R_j$. Write $S=S_1$ and $R=R_1$. Add the following constraints.

\begin{enumerate}
\item For each $j>1$ a partial map $V_j$ from $E_1$ onto $E_j$ satisfies $S_jV_j=V_j S$.
\item Partition $F$ into two events $F_1,F_2$. For $j=1,2$ require a partial map $W_j$ from $Q$ onto $F_j$ satisfying $T W_j=W_j T Q$.
\item Require a partial map $U$ from $F+R$ onto $\sum_j E_j$ satisfying
\[
 \left(\sum_j S_j\right)U=U(T+S^2 R).
\]

\end{enumerate}

\subsection{Stability of a single rank}
\begin{proposition}\label{rankbound}
Work in dimension $D$ over any field with two invertible. Suppose every residual has rank at most $\eta$. Write $f(0)=\operatorname{rank}F$, $a(0)=\operatorname{rank}E_1$ and for $h>0$ put $f(h)=\operatorname{rank} T^h$, $a(h)=\operatorname{rank} S^h$. All signs are exact involutions. In the following display the last two estimates hold for every $h\ge0$. We have
\begin{equation}\label{rec}
 \begin{aligned}
 f(0)+c a(0)&=D+O(\eta),\\
 f(h)&=2 f(h+1)+O((h+1)\eta),\\
 c a(h)&=f(h)+a(2h+1)+O((h+1)\eta).
 \end{aligned}
\end{equation}
In particular
\begin{equation}\label{rigidity}
 |\rk F-D\theta_c|\le C_c\eta .
\end{equation}
All constants are effective and independent of the field and $h$.

\end{proposition}
\begin{proof} Matrix errors below are measured by rank. They add under sums, do not increase under multiplication on either side, and bound changes of rank. Thus fixed substitutions cost $O(\eta)$. For a map $A$ supported on an event $P$, meaning $PA=AP=A$ up to $O(\eta)$, set $A^{[0]}=P$ and use ordinary powers thereafter. All its powers have the same support to error $O(\eta)$ independently of $h$, by the outer factors. For a fixed number of such maps on disjoint events, the powers of their sum agree with the sums of their powers up to $O((h+1)\eta)$ by multiplying one more time, since each mixed product at that step costs $O(\eta)$. The rank of the sum of the separate powers differs from the sum of ranks by $O(\eta)$. For the lower bound multiply the sum on the left by the block column of events and on the right by the block row, recovering the block diagonal to that accuracy.

If $V$ is a partial map between two supports and $BV=VA$ up to $O(\eta)$, then $B^{[h]}V=VA^{[h]}$ up to $O((h+1)\eta)$ by telescoping. Multiplying by $V^*$ on the right recovers $B^{[h]}$ on the left, and multiplying instead on the left recovers $A^{[h]}$ on the right. Thus the two power ranks differ by $O((h+1)\eta)$. The argument also works for a rectangular block row $V$ with reverse block column.

Apply this first to the $V_j$ and then use the partition of identity to get the first line of \eqref{rec}. For the second use the row $(W_1,W_2)$ from two copies of $Q$ onto $F$, with the block diagonal of two copies of $TQ$ on the source. Off-diagonal products of reversed and forward maps vanish to the required accuracy by the disjoint final events. For the third use $U$ and the disjoint sums above. In both cases the exponent rule follows from a single calculation. For $A=T$ or $S$ with final event $P$ and $l=1$ or $2$, the map $A^lP$ is supported on $P$ and
\[
 (A^lP)^{[h]}=A^{lh}P+O((h+1)\eta).
\]
This follows inductively from $PA=A$ to error $O(\eta)$. The rank on the right before the error is within $O(\eta)$ of $\operatorname{rank}A^{lh+1}$ by $P=AA^*$ and $PA=A$ in opposite directions. This also works for $h=0$, completing \eqref{rec}.

The second line of \eqref{rec} gives $f(h)=2^{-h}f(0)+O((h+1)\eta)$ by forward iteration. Iterate the last line along $h_i=2^i-1$. The terminal term is bounded by $D c^{-i}$ and the errors are summable since $2/c<1$. It follows that
\[
 c a(0)=\sum_{i\ge0}c^{-i}f(h_i)+O(\eta)
        =2g_c(1/2) f(0)+O(\eta).
\]
Use the first line of \eqref{rec} and divide by $1+2g_c(1/2)$ to obtain \eqref{rigidity}.
\end{proof}

\section{Integral chains at arbitrary scales}\label{chains}

A chain of length $t$ has $t$ coordinate vectors. Its shift sends each to the next and kills the last. Its initial and final events omit the last and first vectors, respectively. Restricting to the final event shortens each chain by one. Squaring on that event separates the remaining coordinates into chains of lengths $\lfloor t/2\rfloor$ and $\lfloor(t-1)/2\rfloor$. Empty chains are omitted.

\begin{lemma}\label{match}
Let two finite collections of chains have counts of lengths at least $t$ differing by at most $b$ for every $1\le t\le l$, and suppose no length exceeds $l$. One can match coordinates injectively from a subset of the first collection onto a subset of the second, leaving in total at most $bl$ coordinates unused. The matrix $P$ of this partial matching, extended by zero, satisfies
\[
 \rk(BP-PA)\le 4bl+2
\]
for the two shifts $A,B$.
\end{lemma}
\begin{proof}
Total length is the sum of the counts. Match equal lengths first, preserving order. At each length at most $2b$ chains in total remain, by differencing consecutive counts. Concatenate the remaining chains on each side in arbitrary order and match the two lists up to the shorter length. The only possibly bad columns correspond to ends of source chains, preimages of ends of target chains, and the cutoff. There are at most $2bl$ remaining chain ends in all. A source vector past the cutoff has no successor before it. This proves the stated bounds.
\end{proof}

\begin{proposition}\label{build}
For every integer $q\ge1$ the system of Section~\ref{system} has symmetric signs with residuals of rank $O_c(\log(2q))$ and
\[
 \rk F=2q+O(\log(2q)),\qquad D=2q/\theta_c+O_c(\log(2q)).
\]
The signs may be chosen simultaneously over the reals and all fields of characteristic different from two.
\end{proposition}
\begin{proof}
Set $l=1+\lfloor\log_2 q\rfloor$. For $t\ge1$ define
\[
 n_t=\lfloor q\,2^{1-t}\rfloor,\qquad
 m_t=\left\lfloor\frac{n_t+m_{2t}+m_{2t+1}}c\right\rfloor .
\]
Set the second sequence to zero beyond $l$, then compute downwards. Both sequences are nonincreasing in $t$. For the second, compare the two numerators at $t$ and $t+1$, using monotonicity already established at indices greater than $t$. Thus they are the tail counts of genuine chain collections, with multiplicities $n_t-n_{t+1}$ and $m_t-m_{t+1}$ at length $t$. Put the first collection on $F$ and a copy of the second on each $E_j$, using the corresponding shifts $T,S_j$. The copy maps $V_j$ are exact. Summing the first sequence proves the formula for $\rk F$, since the omitted geometric tail is less than two.

For $(W_1,W_2)$ the source consists of two copies of the shortened chains on $F$. Its counts are $2n_{t+1}$ against $n_t$ in the target, a difference of at most one. Apply Lemma~\ref{match} to the row, then split the matching according to the source copy. Take $F_j$ to be the matched range of copy $j$. These disjoint events miss $O(l)$ coordinates of $F$. For $U$ the source counts are $n_t+m_{2t}+m_{2t+1}$, by the two parity lengths above. The target counts are $cm_t$. The difference is between zero and $c-1$. Apply Lemma~\ref{match} again. In both applications the matching extended by zero obeys the support and endpoint equations up to rank $O_c(l)$.

Each component matching lies in a single ambient $D$-space and extends to a permutation there. On each permutation cycle, indexed modulo its length, the maps $i\mapsto-i$ and $i\mapsto1-i$ give the cycle by composition. Thus the permutation is a product of two symmetric involutions. Compose it on the right with the prescribed source event. Relative to the matching this changes at most $O_c(l)$ columns, those of unmatched source coordinates. It gives exactly the word form required of the partial map. The same extension works without any error for the shifts and copy maps. All coordinate events have diagonal signs. Reversed equations are transposes, so all residuals have the stated rank bound. Equation~\eqref{rigidity} now gives the formula for $D$.
\end{proof}

\section{Encoding equations by partitions}\label{compile}

We give details because the penalty in \eqref{rigidity} must survive the conversion. The exact identities of this section work in unital algebras over $\mathbb Z[1/2]$. We use the conjugacy elimination of Slofstra \cite[\S4]{Slo}, giving the formulas below. Every sign variable has a binary partition of positive and negative events and means the difference of those events. Negating a sign exchanges the two parts.

\subsection{Assignments and sums of words}

A partition is a finite list of events whose idempotents sum to identity and annihilate each other in both orders. Events can recur across lists. A conflict between events requires mutual annihilation. As in the operator description of binary constraint systems \cite{CM}, we replace the equations by partitions and conflicts preserving normalized ranks of the original projections.

Here we allow auxiliary binary partitions for naming any sum of selected parts of a partition. Conflict of each outcome with all the inconsistent parts forces the indicated sum by multiplication with the partition of unity. Use fresh assignment parts, with a separate singleton when forcing an event to be zero. Any additional sign name required for an opposite or equal sign can be introduced by conflicts between inconsistent binary parts. In particular a negative target of a conjugacy has its own name.

At first allow conjugacies $iji=k$ of involutions as well. For a commuting family of involutions use a partition indexed by sign assignments, with conflicts against inconsistent signs in the binary partitions of the variables. Multiplying a sign projection by the sum of the assignment partition on either side identifies it with the sum of the matching parts. Hence the variables commute and their joint signs are the given parts. A subset of the assignments is read by a binary partition in the same way. This permits signed products of commuting involutions, declared commutations and constant signs by omitting forbidden assignments. A zero event can also be forced by conflict with the sole part of a singleton partition. Conversely genuine commuting involutions split by products of their sign projections.

Clear denominators in each equation of Section~\ref{system} and write the difference as a sum of signed words. Double the sum and pad by cancelling pairs $I,-I$ to a common number $m=2^a$, $a\ge1$, of summands. Equalize word lengths to a positive common length with identities, using a sign forced to be positive. Two is invertible throughout.

Introduce $a$ pairs of involutions $Z_j,F_j$, commuting except within each pair, where $F_j Z_j F_j=-Z_j$. They commute with the original variables. Let $E_s$ be the joint $Z$-sector indexed by a binary string $s$ and
\[
 Q=m^{-1}\sum_t F^t,\qquad F^t=\prod_j F_j^{t_j}.
\]
This is the joint positive sector of the flips. The symbols $F_j,E_s,Q$ here are local to the register and distinct from the earlier ones. We have $F^t E_s F^t=E_{s+t}$ with binary addition.

For each word position introduce a controlled involution acting in sector $s$ by the signed letter at that position in word $w_s$. Require commutation with the $Z$'s. Use conflicts between its joint sector-and-sign events and the wrong sign of the prescribed original variable, exchanging signs for a negative letter. Thus on each sector the positive and negative parts are contained in the prescribed sign parts, giving equality there by summing. Different original letters need not commute. Put the entire sign of a summand on one letter.

In detail, if $D_{s,\pm}$ are the two controlled parts on $E_s$ and $P_\pm$ are the prescribed parts, then $D_{s,+}+D_{s,-}=E_s$. Multiplying by $P_+$ gives $D_{s,+}=E_sP_+=P_+E_s$. This reasoning requires no commutation of $P_+$ with a control outside that sector.

The product $W$ of the controls in order equals $\sum_s E_s w_s$. Read $Q$ as a binary event of the joint flip partition, and name its sign. Starting at $2Q-I$, successive conjugations by the controls in reverse order produce $2WQW^{-1}-I$. Impose a conflict between its positive event and $Q$. Equivalently
\[
 QWQ=QW^{-1}Q=0.
\]
Since $Q E_s Q=Q/m$ (average the translates of $E_s$), these equations give $(\sum_s w_s)Q=0$ and its reversed-word counterpart. Each word commutes with the sectors and $E_t Q E_t=E_t/m$. Sandwiching and summing over $t$ gives the two desired equations on the whole space. Conversely tensor an original solution with $m$ coordinates, taking the usual signs and flips on binary strings. Both conflicts follow, since inversion of a signed word in involutions is reversal. The same signs and flips serve the whole finite system.

\subsection{Eliminating conjugacies}

Here are the two doubling steps, following Slofstra. Other partitions, conflicts and commuting sign relations on the old variables are retained.

For each involution $x$ of the current system introduce involutions $y_x,z_x,w_x$ and one common involution $f$. Impose
\[
 x=y_x z_x=f w_x,\qquad y_x z_{x'}=z_{x'} y_x,\qquad f y_x f=z_x
\]
with commuting factors in each defining product. Replace $aba=c$ by $w_a y_b w_a=z_c$. Conjugating this last relation by $f$ gives $w_a z_b w_a=y_c$, recovering $aba=c$ by multiplication and conjugation by $f$. Conversely duplicate all original operators diagonally and take
\[
 \begin{gathered}
 y_x=\operatorname{diag}(x,I),\quad z_x=\operatorname{diag}(I,x),
 \quad f=T(I,I),\quad w_x=T(x,x),\\
 T(g,h)=\begin{pmatrix}0&g\\h&0\end{pmatrix}.
 \end{gathered}
\]
Every remaining conjugacy $iji=k$ has $j,k$ commuting.

For each such conjugacy impose the following triples of commuting involutions with product identity, using fresh $u_1,\ldots,u_7$ for each relation.
\[
 (i,u_1,u_2),\ (j,u_2,u_3),\ (u_3,u_4,u_5),\quad
 (i,u_5,u_6),\ (k,u_6,u_7),\ (u_1,u_4,u_7).
\]
They give $iji=u_1u_3u_5u_6=u_1u_4u_6=u_7u_6=k$. For the converse double the space once for all relations, duplicate the preceding operators diagonally and use in order
\[
 T(i,i),\ T(I,I),\ T(j,j),\ T(ji,ij),\
 \operatorname{diag}(jij,i),\
 \operatorname{diag}(jk,I),\
 \operatorname{diag}(j,k).
\]
Multiplying the first two entries of the six triples gives respectively $u_2,u_3,u_5,u_6,u_7,u_7$, using $iji=k$ and $jk=kj$. All are involutions, so each pair in a triple commutes.

This leaves only partitions and conflicts. The fixed amplification factor is $4m$, with old events repeated diagonally. For symmetric signs over the reals, all forward extensions are symmetric on signs and events. Indeed a control is a direct sum of symmetric signs, conjugations are orthogonal, the two off-diagonal blocks in each displayed $T$ are transposes, and products in the partitions use commuting projections. The same statements hold for transpose over the fields in Section~\ref{chains}.

\subsection{A parity obstruction in characteristic two}

We use the magic square \cite{Mer,CM} to separate characteristic two. Add a separate three-by-three square of binary variables. Use a joint assignment partition for each row and column allowing precisely even parity of negative outcomes, except for odd parity in the last column. Include the conflicts with inconsistent variable outcomes. This description uses no division.

When two is invertible the square can be added by a tensor factor of dimension four. Put $Z=\operatorname{diag}(1,-1)$ and let $X$ interchange two coordinates. Write $A'=Z\otimes I,B'=I\otimes Z,C'=I\otimes X,D'=X\otimes I$. Use
\[
 \begin{pmatrix}
 A' & B' & A'B'\\
 C' & D' & C'D'\\
 A'C' & B'D' & A'C'B'D'
 \end{pmatrix}.
\]
The pairs $A',D'$ and $B',C'$ anticommute, all other pairs of generators commute. This gives commuting lines with the prescribed products, since $A'C'B'D'=-A'B'C'D'$.

In characteristic two the sum of the three negative events in a line equals its prescribed parity times the identity. Indeed each negative event is the sum of the matching assignment parts by the binary partitions and conflicts, without using signs. Summing the six equations gives $0=I$.

\section{Exact optimization and finite ranks}\label{opt}
\subsection{A penalty independent of dimension}

Let $H_0$ have one vertex per event name, cliques on the partition lists and edges for the conflicts. Every vertex occurs in a list. Use distinct names within a list and fresh auxiliary events as above so no loop is needed. Let $b$ count the lists, with multiplicity, and $e$ be the positive event representing $F$.

In an arbitrary packing of $H_0$ in dimension $D$ write $r_p$ for the rank at event $p$. Define
\[
 \delta=\sum_{\text{lists }B}\left(D-\sum_{p\in B}r_p\right).
\]
Each summand is exactly the rank of the residual of the partition sum, since the idempotents annihilate one another. There is an effective positive integer $K$ such that
\begin{equation}\label{penalty}
 r_e\le D\theta_c+K\delta
\end{equation}
simultaneously in all the models.

Indeed take the free associative unital algebra on the event symbols over $\mathbb Z[1/2]$ modulo idempotence, both products on edges, and the partition sums. In this quotient the computations in Section~\ref{compile} give every equation of Section~\ref{system}, using $2p_+-I$ for each original sign so its positive event is exactly $p_+$. Thus each residual polynomial belongs to the two-sided ideal of the defining relations. A finite expression as a sum of left and right multiples exists and can even be found by enumerating polynomial expressions and checking coefficients in the free algebra. Evaluating each summand in a packing over any field of characteristic different from two gives rank at most $\delta$. Hence one effective constant times $\delta$ suffices for $\eta$ in \eqref{rigidity}. In characteristic two apply the identical ideal argument over $\mathbb F_2$ to the identity element by the parity contradiction. This gives $D\le K_2\delta$. Taking a common integer upper bound for both constants proves \eqref{penalty}.

\subsection{From small errors to exact zero products}

\begin{lemma}\label{repair}
Put $A=16m$, with $m$ the register size of Section~\ref{compile}. From a system of symmetric signs in dimension $D$ as in Proposition~\ref{rankbound}, with residual ranks at most $\eta$, one obtains a packing of $H_0$ in dimension $M=AD$ with
\[
 \delta=O_c(\eta),\qquad r_e=A\rk F+O_c(\eta).
\]
Here two is invertible. The packing may be taken orthogonal over the reals.
\end{lemma}
\begin{proof}
The forward constructions of Section~\ref{compile} consist of fixed-size block matrices with entries that are noncommutative polynomials over $\mathbb Z[1/2]$ in the initial signs. In particular inverses of words are read in reverse order. The register contributes $m$, the two doublings contribute four and the square contributes four. Each block of each asserted relation vanishes in the algebra on the original signs modulo their squares minus the identity and the equations of Section~\ref{system} with reversals. This follows by doing the forward calculations in that algebra. The transposed identities for events also hold there, with transpose on the blocks accompanied by word reversal on entries. The event $e$ is a repeated copy of $F$.

Express every such block residual as a finite sum of two-sided multiples of the defining polynomials, as above. Evaluating on the given signs costs $O_c(\eta)$ in rank per block, hence also for the entire residual by subadditivity. This includes the symmetry residuals, since each initial sign is symmetric. This argument uses a fixed list of expressions, so its constants work over all the indicated fields.

Write $B_p$ for the resulting approximate events. Over the reals replace them by their symmetric parts, at rank cost $O_c(\eta)$. Rank errors of this order persist under every fixed product and sum. The invariant space $\ker(B_p^2-B_p)$ has codimension $O_c(\eta)$. Keep $B_p$ there and extend by zero on a complement, orthogonal over the reals. This changes rank by at most that codimension in the rank metric. We have exact idempotents $J_p$ with products of rank $O_c(\eta)$ on edges. In each image retain
\[
 U_p=\operatorname{im}J_p\cap\bigcap_{q\sim p}\ker J_q .
\]
Its codimension in the image is at most $\sum_{q\sim p}\rk(J_qJ_p)$, by restricting the neighbor maps to that image. Follow $J_p$ by a projection of its image onto $U_p$, orthogonal over the reals. These idempotents annihilate one another on edges because their kernels contain the old kernels. In the real case they are orthogonal projections onto the smaller subspaces. All changes cost $O_c(\eta)$ in rank in total. In particular the partition residuals and the change to the rank of the distinguished event have the required bounds.
\end{proof}

\subsection{The unweighted graphs}
\begin{proof}[Proof of Theorems~\ref{main} and~\ref{rate}]
Give each event weight $K$ times its number of list occurrences, plus one for $e$. Replace each vertex by that many independent copies, replacing each edge by all cross edges. Call the graph $H_c$. Repeating assignments shows that its packing supremum is at least the weighted one. Choosing a maximum-rank copy at each vertex proves the reverse inequality, in each ambient dimension.

In dimension $M$ the weighted sum equals $K(bM-\delta)+r_e$. Put $J_c=Kb$. By \eqref{penalty} the sum is at most $M(J_c+\theta_c)$, and in characteristic two it is at most $MJ_c$ since $r_e\le M\le K\delta$. In the other characteristics, Propositions~\ref{rankbound} and~\ref{build} and Lemma~\ref{repair} give packings with
\begin{equation}\label{scales}
 M(q)=\frac{2Aq}{\theta_c}+O_c(\log(2q)),\qquad
 \sum_{v\in V(H_c)}r_v\ \ge\ M(q)(J_c+\theta_c)-O_c(\log(2q)).
\end{equation}
Real packings extend to complex ones.

To see why no scales are lost, write $\lambda=2A/\theta_c$ and take $C$ bounding the absolute dimension error in \eqref{scales} in units of $\log(2q)$. For sufficiently large $r$ take
\[
 q=\left\lfloor\frac{r-C\log(2r)}{\lambda}\right\rfloor .
\]
Then $1\le q\le r$ and $0\le r-M(q)\le 2C\log(2r)+\lambda$. Extend every idempotent by zero to dimension $r$. This proves the packing estimate, increasing the implicit constant to handle the finitely many smaller $r$ by zero packings.

Apply Lemma~\ref{layers} with $L=n=|V(H_c)|$ to obtain $G_c$, and put $N_c=L+n-J_c$. Its upper construction takes an ambient-$r$ packing to a common-rank-$r$ representation in dimension $(L+n)r-\sum_v r_v$. The block factorization in Section~\ref{layer} therefore gives the asserted fitting matrices as well. The converse in the lemma gives the matching lower bounds, including $N_c$ in characteristic two. The graph formulas follow. Section~\ref{arithmetic} proves algebraic independence, and every finite-dimensional ratio under consideration is rational.
\end{proof}

The construction is effective in the sense of termination. Its penalty can be obtained by enumeration of finite algebra identities and by summing geometric majorants. This gives no useful bound on practical graph size. The logarithmic loss comes from counting the possible chain lengths separately. Whether it can be replaced by a bounded loss for these graphs remains a further question.

\end{document}